\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Uniqueness of the mean curvature barrier of an isoperimetric region},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title{Uniqueness of the mean curvature barrier of an isoperimetric region}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\subjclass[2020]{Primary 53C23; Secondary 49Q20, 49Q10}
\keywords{isoperimetric region, mean curvature barrier, signed distance, parallel sets, metric measure space}
\newcommand{\DD}{\boldsymbol\Delta}
\newcommand{\RCD}{\operatorname{RCD}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\id}{\mathbf1}
\begin{document}
\begin{abstract}
Every isoperimetric region of finite positive volume in a noncollapsed RCD space of integer dimension at least two has a unique two-sided mean curvature barrier. We obtain a quadratic total variation estimate for the signed-distance Laplacian and a first variation of perimeter at every sufficiently small parallel distance. The boundary satisfies a Poincar\'e inequality with sharp coefficient on round balls. In particular it is connected when that coefficient is positive.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
In smooth Riemannian geometry, the first variation of perimeter under a volume constraint gives constant mean curvature on the regular boundary of an isoperimetric region. Its second variation imposes a stability inequality relating curvature to tangential energy. These statements use a regular hypersurface and its normal field, so their formulation on a nonsmooth metric measure space calls for different objects. Antonelli, Pasqualetto, Pozzetta, and Semola \cite{APPS} introduced sharp two-sided Laplacian comparisons for the signed distance to an isoperimetric region in a noncollapsed RCD space. The resulting mean curvature barrier encodes the curvature in terms of a scalar comparison function. The topological regularity results of Antonelli, Pasqualetto, Pozzetta, and Violo \cite{APPV} also apply when the volumes of unit balls have no uniform positive lower bound.

Pozzetta's Question~3.8 in \cite{Poz} asks whether the mean curvature barrier is unique. The parallel-set first variation in the RCD setting was left open in \cite[Remark~3.12]{APPS}. These questions connect the Laplacian comparison with the actual variational geometry of a fixed region. We prove uniqueness by a volume-preserving exchange between two boundary sites and quantitatively identify the first-order signed-distance flux. The resulting stability inequality recovers the sharp sphere coefficient and yields connectedness of the boundary when the curvature coefficient is positive.

Let \(N\ge2\) be an integer, \(K\in\mathbb R\), and let \((X,d,m)\) be \(\RCD(K,N)\) with \(m=\mathcal H^N\). Let \(E\) minimize perimeter at its volume, with \(0<m(E)<m(X)\), \(m(E)<\infty\). Use the density-one open representative. Put \(S=\partial E\), \(\sigma=|D\id_E|\), \(A=\sigma(X)\), \(f=d(\cdot,E)-d(\cdot,X\setminus E)\), and \(E_r=\{f<r\}\). Thus \(f>0\) on the exterior. Define \(s_c''+Ks_c/(N-1)=0,\ s_c(0)=1,\ s_c'(0)=c/(N-1)\) and
\[
 H_c=(N-1)s_c'/s_c,\qquad \kappa_c=K+c^2/(N-1).
\]
Near zero, \(H_c(r)=c-\kappa_c r+O(r^2)\). A barrier \(c\) has \(\DD f\le H_c(f)m\) outside and \(\DD f\ge H_c(f)m\) inside, in a fixed two-sided neighborhood of \(S\). The usual global definition implies these local inequalities. Throughout, \(E\) denotes a fixed isoperimetric region.
\begin{theorem}\label{main}
There is exactly one mean curvature barrier \(c\) for \(E\). For \(t\downarrow0\) and \(r\to0\) with either sign,
\[
 |\DD f-cm|(\{|f|\le t\})=O(t^2),\qquad P(E_r)=A+cAr+O(r^2).
\]
For compactly supported Lipschitz \(u:S\to\mathbb R\),
\begin{equation}\label{stable}
 \kappa_c\int_S(u-\bar u)^2\,d\sigma\le\int_S(\ell_Su)^2\,d\sigma .
\end{equation}
Here \(\bar u=A^{-1}\int_Su\,d\sigma\) and \(\ell_Su(x)\) is the infimum, as the ball about \(x\) shrinks, of its two-point Lipschitz constant on the ball intersected with \(S\), using the restricted metric. Consequently \(S\) is connected if \(\kappa_c>0\).
\end{theorem}
The existence of a barrier and one-sided tube comparisons are established in \cite[Theorem~3.3 and Corollary~3.13]{APPS}; for the regular representative see \cite{APPV}. The proof below applies to possibly unbounded isoperimetric regions within the class \(m=\mathcal H^N\), even with infimum zero for the volumes of unit balls. Local regularity and the perimeter representation give \(0<A<\infty,\ m(S)=0\), with \(\sigma\) nonatomic and supported on \(S\) (cf. the perimeter rectifiability theorem of \cite{BPS}); any ball at a boundary point meets both phases in positive measure and the local Poincar\'e inequality gives full support. The signed distance is 1-Lipschitz with \(|\nabla f|=1\) almost everywhere; locality of gradients then gives \(m\{f=r\}=0\) for every \(r\).

Section~\ref{sec:flux} derives the variable-height volume and flux identities. Section~\ref{sec:exchange} uses equal-volume exchanges to prove uniqueness and control the Laplacian remainder, and then calibrates the parallel perimeter. Section~\ref{sec:stability} proves the boundary stability inequality, and Section~\ref{sec:examples} presents sharpness and two examples explaining the geometric assumptions.

\section{Flux of a variable-height displacement}\label{sec:flux}
\begin{lemma}[Variable-height volume and flux]\label{lem:flux}
Let \(a\) be a barrier on the exterior and \(b\) on the interior. The signed-distance Laplacian on the two-sided band has the decomposition \eqref{eq:flux} with nonnegative measures \(\mu_+,\mu_-\) on the respective open sides. For uniformly bounded continuous \(w_t\to w\) uniformly, the sets \(F_t=\{f<t w_t\}\) satisfy the volume and first-moment limits \eqref{eq:height}. For a compactly supported Lipschitz height \(w\) of bounded height and slope, \(F=\{f<tw\}\) satisfies the exchange estimate \eqref{eq:exchange}, with \(V_+=m(F\setminus E)\) and \(V_-=m(E\setminus F)\).
\end{lemma}
\begin{proof}
For a barrier known to exist by \cite[Theorem~3.3]{APPS}, denoted temporarily by \(c_0\), tube comparison \cite[Corollary 3.13]{APPS} gives \(m\{0<\pm f<r\}\le A\int_0^r s_{\pm c_0}^{\,N-1}(z)\,dz=Ar+O(r^2)\). A one-sided linear approximation to \(\id_E\) of width \(r\) converges in \(L^1\) and its variation is \(r^{-1}\id_{\{0<\pm f<r\}}m\). Lower semicontinuity on open sets and the total mass upper bound give weak convergence of both measures to \(\sigma\), with convergence of total masses. The corresponding slabs from \(r\) to \(2r\), divided by \(r\), have the same weak limit.

Allow constants \(a\) on the exterior and \(b\) on the interior; write \(H=H_a\) or \(H_b\) accordingly, and \(\mu_+=H(f)m-\DD f\) on \(f>0\), \(\mu_-=\DD f-H(f)m\) on \(f<0\), extending both by zero on \(S\). On the full band,
\begin{equation}\label{eq:flux}
 \DD f=H(f)m-\mu_++\mu_- .
\end{equation}
Indeed multiply a nonnegative compactly supported Lipschitz test \(\phi\) by the cutoff \(\min(1,(\pm f-\epsilon)_+/\epsilon)\). The boundary term in integration by parts is \(\mp\epsilon^{-1}\int_{\epsilon<\pm f<2\epsilon}\phi\,dm\), tending to \(\mp\int\phi\,d\sigma\). The other terms have finite limits; monotone convergence on the nonnegative remainders proves local finiteness. Adding the two tests cancels the boundary terms.

For uniformly bounded continuous \(w_t\to w\) uniformly, put \(F_t=\{f<t w_t\}\), \(\delta_t=m(F_t)-m(E)\). Then
\begin{equation}\label{eq:height}
 \delta_t/t\longrightarrow\int_Sw\,d\sigma,\qquad
 t^{-2}\int f(\id_{F_t}-\id_E)\,dm\longrightarrow\tfrac12\int_S w^2\,d\sigma .
\end{equation}
Indeed push \(m/t\) restricted to \(|f|<M_0t\) by \(x\mapsto(x,f(x)/t)\), with \(M_0>\sup_t\|w_t\|_\infty\). By the one-sided limits on each height interval and tightness this converges to \(\sigma\otimes dr\) on \(X\times[-M_0,M_0]\). The two graphs \(r=0,\ r=w(x)\) have zero product measure. Integration of the signed indicator between them and its product with \(r\) yields the formulas; sandwich between \(w\pm\epsilon\) for varying heights.

For compactly supported \(w\), \(|w|\le M,\ \Lip w\le L,\ tL<1/2\), put \(g=f-tw,\ F=\{g<0\}\). Its levels have zero measure since \(|\nabla g|\ge1-tL\) almost everywhere. Write \(V_+=m(F\setminus E)\), \(V_-=m(E\setminus F)\). Let \(R_\epsilon(y)\) equal one for \(y\le0\), decrease linearly to zero at \(\epsilon\), and vanish thereafter. Define \(\nu_{t,\epsilon}=\epsilon^{-1}\id_{0<g<\epsilon}\langle\nabla g,\nabla f\rangle m\), with \(\nu_{0,\epsilon}\) defined using \(g=f\). Integration by parts against \(\xi=R_\epsilon(g)-R_\epsilon(f)\) gives
\[
 \int\phi\,d(\nu_{t,\epsilon}-\nu_{0,\epsilon})
  =\int\phi\xi\,d\DD f+\int\xi\langle\nabla\phi,\nabla f\rangle\,dm .
\]
Since \(w\) has compact support and \(g=f\) outside it, \(\xi=R_\epsilon(g)-R_\epsilon(f)\) itself is a compactly supported Lipschitz test. Thus we may take \(\phi=1\) directly. As \(\epsilon\downarrow0\), \(\xi\to1\) on \(\{0<f\le tw\}\) and \(\xi\to-1\) on \(\{tw<f<0\}\); using \eqref{eq:flux} and bounded convergence for the locally finite remainder measures yields the limiting total normal flux:
\[
 \mathcal F_t=A+\int H(f)(\id_F-\id_E)\,dm
 -\mu_+\{0<f\le tw\}-\mu_-\{tw<f<0\}.
\]
The asymmetric endpoint conventions retain any possible mass at a deformed level. Since the approximating normal fluxes have nonnegative densities, \(\mathcal F_t\ge0\); the tube volume bound and nonnegative remainders give \(\mathcal F_t\le A+O(t)\).

For \(z=\langle\nabla g,\nabla f\rangle\ge1-tL\) the Hilbertian gradient identity gives
\[
 |\nabla g|^2=z^2+t^2\bigl(|\nabla w|^2-\langle\nabla w,\nabla f\rangle^2\bigr).
\]
Hence \( |\nabla g|\le z\bigl(1+\frac{t^2\gamma^2}{2(1-tL)^2}\bigr)\) whenever \(\gamma\ge|\nabla w|\). On \(F\triangle E\subset\{|f|\le tM\}\) we have \(|H_a(f)-a|+|H_b(f)-b|\le C_1t\), and \(V_++V_-\le C_2t\) by tube comparison. Consequently,
\[
 \int H(f)(\id_F-\id_E)\,dm=aV_+-bV_-+O(t^2).
\]
The extra angle factor with \(\gamma=L\) contributes at most \(t^2L^2\mathcal F_t/[2(1-tL)^2]=O(t^2)\) in the limit. The linear cutoffs \(R_\epsilon(g)\) converge in \(L^1\) to \(\id_F\); lower semicontinuity yields
\begin{equation}\label{eq:exchange}
 P(F)-A\le aV_+-bV_-+C t^2-\mu_+\{0<f\le tw\}-\mu_-\{tw<f<0\}.
\end{equation}
The constant depends only on \(M,L\), the fixed model and tube comparison bounds, and \(A\); in particular it is independent of the location and diameter of \(\operatorname{supp}w\).
\end{proof}

\section{Exchange and the first variation}\label{sec:exchange}
\begin{proposition}[Uniqueness and quadratic total variation]\label{prop:unique}
The mean curvature barrier \(c\) of a fixed isoperimetric region is unique. For sufficiently small \(t>0\),
\[
 |\DD f-cm|(\{|f|\le t\})=O(t^2).
\]
\end{proposition}
\begin{proof}
Choose nonnegative Lipschitz bumps \(h_i\) supported in disjoint \(B_{2r}(x_i)\), equal to 1 on \(B_r(x_i)\), with \(x_i\in\operatorname{supp}\sigma\) and the balls \(B_{5r}(x_i)\) disjoint, for \(i=1,2\). This is possible by nonatomicity. Each \(d_i=\int h_i\,d\sigma>0\). A perturbation of either sign and size \(s\) changes volume in absolute value by \(d_i s+o(s)\). Volume is continuous in \(s\) by the zero-measure level property and dominated convergence in a tube. Thus one can change exactly any small \(v>0\) using \(s_i\le2v/d_i\). If two barriers \(a<b\) existed, use the smaller exterior and larger interior constant, and take the height \(s_1h_1-s_2h_2\) exchanging \(v\) in each direction. Divide this height by \(v\) to obtain uniform height and slope bounds in \eqref{eq:exchange}. Isoperimetry would give \(0\le(a-b)v+O(v^2)\), impossible. Denote the unique value by \(c\).

To control the remainders globally, fix \(x_i\) and a base point \(o\); choose bounded compactly supported cutoffs \(\eta_{i,R}\) equal to zero on \(B_{3r}(x_i)\) and one on \(B_R(o)\setminus B_{4r}(x_i)\), with Lipschitz constants independent of \(R\ge1\). The outward perturbation \(t\eta_{i,R}\) adds at most \(C t\) volume by tube comparison; cancel this volume by \(-s h_i\), \(s=O(t)\). The supports are disjoint. In \eqref{eq:exchange} the linear terms cancel and isoperimetry now bounds the captured \(\mu_+\)-mass by \(Ct^2\) uniformly in \(R\); reverse the signs for \(\mu_-\). Exhaust \(X\) and repeat with the other bump. Since the two excluded balls are disjoint, their complements cover \(X\). The two remainders on the open \(t\)-tube thus have mass \(O(t^2)\). Formula \eqref{eq:flux}, \(|H_c-c|=O(t)\) and the tube-volume bound prove the total variation claim, using a \(2t\)-tube to include its closed \(t\)-subtube.
\end{proof}

\begin{proposition}[Calibration and parallel perimeter]\label{prop:parallel}
For any measurable \(F\) differing from \(E\) only in \(\{|f|\le t\}\), at all sufficiently small \(t>0\) the calibration estimate \eqref{eq:cal} holds. In particular, for both signs of sufficiently small \(r\),
\[
 P(E_r)=A+cAr+O(r^2),\qquad
 m(E_r)=m(E)+Ar+\tfrac12 cAr^2+O(|r|^3).
\]
The perimeter derivative for every fixed compactly supported Lipschitz height is \(c\int_S w\,d\sigma\).
\end{proposition}
\begin{proof}

For any measurable \(F\) differing from \(E\) only in \(|f|\le t\), one has
\begin{equation}\label{eq:cal}
 P(F)\ge A+c(m(F)-m(E))-Ct^2 .
\end{equation}
For finite perimeter, strictly approximate \(\id_F\) by \(0\le v_j\le1\) Lipschitz in \(L^1\). Make these one on \(f\le-2t\) and zero on \(f\ge2t\) by interpolation in the strips \((-2t,-t)\) and \((t,2t)\), where \(F=E\); the extra variation is at most \(\|v_j-\id_F\|_1/t\). Fix \(0<\epsilon<t\). Choose compactly supported Lipschitz exhaustion cutoffs \(\chi_R\), equal to one on \(B_R(o)\), valued in \([0,1]\) and with slope at most \(1/R\). Test against the compactly supported function \(\chi_R(v_j-R_\epsilon(f))\). Since the difference is supported in \(\{|f|\le2t\}\), has absolute value at most one, and \(|\nabla f|=1\) almost everywhere, the cutoff derivative costs at most \(m\{|f|\le2t\}/R\). Proposition~\ref{prop:unique} controls the signed Laplacian error by \(Ct^2\) on this band. The other gradient terms are integrable. Letting \(R\to\infty\) before removing the approximations gives
\[
 \int|\nabla v_j|\,dm-\epsilon^{-1}m\{0<f<\epsilon\}
 \ge c\int(v_j-R_\epsilon(f))\,dm-Ct^2 .
\]
The cutoff error tends to zero because the tube has finite mass. Let \(j\to\infty\) and then \(\epsilon\downarrow0\). For \(F=E_r\), take the cutoffs \(R_\epsilon(f-r)\) directly with \(|r|+\epsilon\) sufficiently small. Pairing their gradients with \(-\nabla f\) gives equality with their gradient norms. The same compact exhaustion and Laplacian error bound on \(\{|f|\le |r|+\epsilon\}\), followed by \(\epsilon\downarrow0\), yields the reverse inequality by lower semicontinuity of perimeter. This applies at every \(r\) because \(m\{f=r\}=0\). Thus at every small nonzero \(r\),
\[
 P(E_r)=A+c(V(r)-V(0))+O(r^2),\qquad V(r)=m(E_r).
\]
Since \(V(r)-V(0)=\int_0^rP(E_s)\,ds=O(|r|)\) by coarea and comparison, substitution and integration give \(P(E_r)=A+cAr+O(r^2)\) and \(V(r)=V(0)+Ar+\frac12cAr^2+O(|r|^3)\). For any fixed compactly supported Lipschitz height \(w\), \eqref{eq:exchange} and \eqref{eq:cal} similarly give the derivative of perimeter at \(t=0\) for \(\{f<tw\}\), namely \(c\int_Sw\,d\sigma\).
\end{proof}
\section{Boundary stability}\label{sec:stability}
\begin{proposition}[Boundary Poincar\'e inequality]\label{prop:stability}
The boundary of the fixed isoperimetric region with barrier \(c\) satisfies \eqref{stable}. In particular it is connected if \(\kappa_c>0\).
\end{proposition}
\begin{proof}
First take a compactly supported ambient Lipschitz function \(w\) of zero \(\sigma\)-mean and a fixed bump \(h\ge0\) with positive \(\sigma\)-integral. For every \(\delta>0\), \eqref{eq:height} shows that \(t(w\pm\delta h)\) give volumes bracketing \(m(E)\) for all sufficiently small \(t\). By continuity there are \(a_t\to0\) such that \(w_t=w+a_th\) preserves volume exactly at scale \(t\) (choose a correcting coefficient of least absolute value). Keep the square term in the gradient estimate that led to \eqref{eq:exchange}, taking the gradient majorant \(\gamma=\ell_X w+\Lip(w_t-w)\). The flux identity against compactly supported Lipschitz tests shows that \(\nu_{t,\epsilon}\rightharpoonup\sigma\) as \(t,\epsilon\downarrow0\): the model measure and both remainders are locally finite and have no mass on \(S\), while the varying tests have difference supported in shrinking tubes. The fluxes have bounded total mass and \(\ell_Xw\) is upper semicontinuous with compact support. Thus the upper limit of the angle term divided by \(t^2/2\) is bounded by \(\int_S(\ell_Xw)^2\,d\sigma\). In the model term the constant contribution is zero by exact volume correction; the linear term \(-\kappa_c f\) contributes \(-\kappa_c\int_S w^2\,d\sigma\) after this same division, by \eqref{eq:height}; the quadratic remainder is \(O(t^3)\) before division. The measure remainders are nonpositive. Isoperimetry implies
\[
 \kappa_c\int_Sw^2\,d\sigma\le\int_S(\ell_Xw)^2\,d\sigma .
\]

For compactly supported Lipschitz \(u:S\to\mathbb R\) of zero mean, the case \(u=0\) is immediate. Otherwise cover \(D=\operatorname{supp}u\) by finitely many \(B_{r/2}(x_i)\), \(x_i\in D\). Extend \(u\) from \(S\cap B_{3r}(x_i)\) with its local Lipschitz constant \(L_i\) by the McShane infimum formula and truncate to its original sup norm. Mix these extensions by normalized weights \((2r-d(\cdot,x_i))_+\), including the zero extension with weight \(\min(r,(d(\cdot,D)-r/2)_+)\). The sum is bounded away from zero: within \(r\) of \(D\) some center is within \(3r/2\); otherwise the zero weight is at least \(r/2\). The resulting compactly supported \(w_r\) equals \(u\) on \(S\). Let \(\theta_i\) denote the normalized weights and \(u_i\) the corresponding truncated McShane extensions, including \(u_0=0\). Fix \(x\in S\). All components whose weights are nonzero arbitrarily close to \(x\) satisfy \(u_i(x)=u(x)\): for \(i>0\) one has \(d(x,x_i)\le2r\), hence \(x\in B_{3r}(x_i)\), and the zero weight vanishes near \(D\). The finitely many other components may be omitted on a sufficiently small neighborhood of \(x\). For \(y,z\) in this neighborhood, use \(\sum_i\theta_i\equiv1\) to write
\[
 \begin{split}
 w_r(y)-w_r(z)
 &=\sum_i\theta_i(y)(u_i(y)-u_i(z))\\
 &\quad+\sum_i(\theta_i(y)-\theta_i(z))(u_i(z)-u(x)).
 \end{split}
\]
The first sum is bounded in absolute value by \(L_xd(y,z)\), where \(L_x=\Lip(u;S\cap B_{6r}(x))\); indeed \(B_{3r}(x_i)\subset B_{6r}(x)\) for every active component. The second is bounded by \(C_rd(y,z)d(z,x)\) since the weights and extensions are Lipschitz and \(u_i(x)=u(x)\) for every active index. Taking the supremum of two-point difference quotients on a shrinking ball about \(x\) proves \(\ell_Xw_r(x)\le L_x\). Apply the ambient inequality and use bounded convergence as \(r\downarrow0\). To center on a possibly unbounded boundary, take Lipschitz cutoffs \(\chi_R\) equal to one on \(B_R\), supported in \(B_{2R}\), of slope at most \(1/R\), and center \(\chi_R(u-b_R)\) with \(b_R=\int\chi_Ru\,d\sigma/\int\chi_R\,d\sigma\). Let \(R\to\infty\) using \(\sigma(X)<\infty\) and the bound \(\chi_R\ell_Su+|u-b_R|/R\) on its local slope. This proves \eqref{stable}, also for bounded locally Lipschitz \(u\) with square-integrable slope. On a disconnected boundary the indicator of a nontrivial relatively clopen set is locally constant and has zero local slope. Its cutoff multiples are Lipschitz on each compact ball (by compactness and the two clopen pieces); the same centering and exhaustion argument therefore applies. It has positive variance by full support. Thus \(\kappa_c>0\) forces connectedness.
\end{proof}

\section{Sharpness and examples}\label{sec:examples}
\noindent\emph{1. Sharpness on Euclidean balls.} For a Euclidean ball of radius \(R\), \(c=(N-1)/R\) and \(\kappa_c=(N-1)/R^2\). On its boundary \(u=x_1\) has mean zero and squared norm \(AR^2/N\); the squared tangent slope is \(1-x_1^2/R^2\) and integrates to \(A(N-1)/N\). This attains equality. \medskip\noindent\emph{2. Non-isoperimetric doubled disc.} Double two flat unit discs along their boundary and take one disc for \(E\). Its signed distance satisfies \(\Delta f=1/(1+f)\) inside and \(-1/(1-f)\) outside; every \(c\in(-1,1)\) satisfies the two comparisons with \(H_c(f)=c/(1+cf)\). Here the disc \(E\) fails to minimize perimeter for its volume \cite[Remark~3.8]{APPS}, illustrating the role of isoperimetric minimality in uniqueness.

\medskip\noindent\emph{3. Weighted line with atomic perimeter.} On the weighted line \(dm=e^{-|x|}dx\) the half-line ending at zero is isoperimetric of mass and perimeter one. In the local cumulative-volume coordinate \(s\in(0,2)\), the endpoint cost is \(\min(s,2-s)\). A competitor of length one with different one-sided traces at \(s=1\) already pays one. For two zero traces, add the interval endpoint costs on each side, which dominate their lengths; for two one traces apply the argument to the complement. The signed-distance Laplacian is \(+1\) inside and \(-1\) outside as a density against \(m\). For \(K=-1/(N-1)\), \(c=\pm1\) give \(H_c=c\); both work. Here perimeter is a single atom, so a second site for the exchange need not exist. The line satisfies \(\RCD(-1/(N-1),N)\): the smooth potentials \(V_\delta(x)=\sqrt{x^2+\delta^2}\) have \(V_\delta''\ge0\), \(|V_\delta'|\le1\), hence weighted Ricci curvature at least \(-1/(N-1)\); convergence of the densities locally uniformly and stability under pointed measured convergence give the stated bound. This example lies outside the noncollapsed class \(m=\mathcal H^N\), and shows why the nonatomic perimeter used by the two-site exchange cannot be omitted from that argument.
\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}